\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor,hyperref}
\definecolor{link}{HTML}{174F69}
\hypersetup{colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
 pdftitle={Frankl's conjecture at cube density 17/48},pdfauthor={Christopher D. Long}}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\ff}{\widehat f}
\newtheorem{thm}{Theorem}
\title{Frankl's conjecture at cube density $17/48$}
\author{Christopher D. Long}
\date{10 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
We prove that a union-closed family occupying at least $17/48$ of the
Boolean cube on its union has an element in at least half its members.
The proof combines Karpas's bound on the external upper shadow with a
Boolean influence inequality. We bound the odd Fourier mass by rounding
the even part to a quadratic polynomial, then apply the antipodal
edge-isoperimetric theorem of Ellis and Leader to two families.
The constant $17/48$ is sharp for the final comparison of boundary profiles.
\end{abstract}

A family $\F$ is union-closed if $A\cup B\in\F$ whenever $A,B\in\F$.
Its cube density is $|\F|/2^n$, where $n$ is the size of its union. Write $[n]=\{1,\dots,n\}$.
\begin{thm}\label{main}
Let $\F$ be a finite union-closed family with nonempty union $[n]$. If
$|\F|\ge (17/48)2^n$, some element belongs to at least half the members.
\end{thm}
Balla, Bollob\'as and Eccles proved the conclusion at cube density $2/3$ \cite{BBE}.
Eccles lowered the threshold to $2/3-1/104$ \cite{E}. Karpas obtained
$1/2-c$ for an unspecified absolute $c>0$ \cite[Theorem 1.4]{K}.
Two recent working notes give explicit thresholds of $127/256$
\cite{Asaka} and $1/2-1/200000$ \cite[Claim 4(a)]{AIT}.
Gendler extended the half-density theorem to product measures \cite{Gendler}.
Our proof uses Karpas's external-shadow bound and a Boolean inequality
that applies to arbitrary subsets of the cube.

\section{A Boolean inequality}
Use the uniform measure on $\{-1,1\}^n$. For $f$ with values in $\{-1,1\}$ let $\ff(S)=\E[f(x)\prod_{i\in S}x_i]$ and let
\[
 I(f)=\sum_i\Pr(f(x)\ne f(x^{\oplus i}))=\sum_S |S|\ff(S)^2,\qquad
 B=\sum_i|\ff(\{i\})|.
\]
Here $x^{\oplus i}$ reverses bit $i$. For a set $A$, we use $I(A)=I(2\mathbf1_A-1)$, the number of edges leaving $A$ divided by $2^{n-1}$.
\begin{thm}\label{bool}
If $0<|\E f|\le 7/24$ and $I(f)+B\le2$, then $I(f)=2$ and $B=0$.
\end{thm}
\noindent\textit{Proof of Theorem~\ref{bool}.}
Negating $f$ if necessary, take $\E f=-m$ with $0<m\le7/24$. Write $a_i=|\ff(\{i\})|$. Parseval and the hypothesis give
\begin{equation}\label{tail}
 \sum_{|S|\ge3}(|S|-2)\ff(S)^2+\sum_i a_i(1-a_i)\le2m^2.
\end{equation}
Each $a_i\le1-m$ by conditioning on bit $i$, hence $mB\le 2m^2$ and $B\le2m\le7/12$. As $B(1-B)\le 2m^2\le 2(7/24)^2$, we have $B<1/2$ because on $[1/2,7/12]$ the left side is at least $35/144>2(7/24)^2$. Consequently
\begin{equation}\label{nu}
 \nu:=\Pr(f(x)\ne f(-x))=\sum_{|S|\ \mathrm{odd}}\ff(S)^2\le2m^2.
\end{equation}
Indeed $a_i^2\le a_i(1-a_i)$, and the equality follows by taking the squared norm of $(f(x)-f(-x))/2$.

Put $A=\{f=1\}$ and $-A=\{-x:x\in A\}$. Both $C=A\cap(-A)$ and $D=A\cup(-A)$ are antipodal. Their respective densities are
\[
 c=\frac{1-m-\nu}{2},\qquad d=\frac{1-m+\nu}{2}.
\]
Since $\nu\le2m^2\le m$, we have $0\le c\le d\le1/2$. Edge boundary is submodular, as is seen on each edge separately. Hence
\begin{equation}\label{sub}
 2I(f)= I(A)+I(-A)\ \ge\ I(C)+I(D).
\end{equation}
We will show that the right side is at least $4$, forcing $I(f)=2$ and $B=0$.

\section{Rounding the even part}\label{sec:rounding}
The next two sections prove the strengthened estimate
\begin{equation}\label{improved}
                          \nu\le1/8 .
\end{equation}
Suppose instead that $\nu>1/8$. Then $1/4<m\le7/24$ by \eqref{nu}. The even part $G(x)=(f(x)+f(-x))/2$ is integer-valued. Its even Fourier coefficients are those of $f$, and its odd coefficients vanish. Subtracting $\nu$ from \eqref{tail} and using $a_i(1-2a_i)\ge0$ gives
\begin{equation}\label{R}
 R=R(G):=\sum_{\substack{|S|\ge4\\|S|\ {\rm even}}}
           \frac{|S|-2}{2}\ff(S)^2\le m^2-\nu/2<R_*:=13/576 .
\end{equation}

\noindent\textbf{Rounding estimates.} The following facts apply to any integer-valued even function $G$. For each unordered pair $e$ write $\epsilon_e$ for the distance of $\widehat G(e)$ to the nearest multiple of $1/4$. The mixed derivative $D_eG=(G_{++}-G_{+-}-G_{-+}+G_{--})/4$, formed by fixing the two bits, takes values on this grid. Its mean is $\widehat G(e)$. Parseval gives
\begin{equation}\label{var}
 r_e:=\sum_{S\supsetneq e}\widehat G(S)^2
   =\operatorname{Var}(D_eG)\ge\epsilon_e(1/4-\epsilon_e).
\end{equation}
Indeed the product of the differences from the two grid points bracketing the mean is nonnegative. For $W=\sum_e\epsilon_e^2$ we have
\[
 W\le\sum_{|S|\ge4}\widehat G(S)^2
 \sum_{e\subset S}\frac{\epsilon_e}{1/4-\epsilon_e}.
\]
Indeed, multiply \eqref{var} by the ratio in the inner sum and add over pairs. Section~\ref{sec:fourth} uses this weighted sum to control all the errors simultaneously.

\noindent\textbf{Two arithmetic lower bounds.}
Round the constant and quadratic coefficients of $G$ to the nearest quarter and discard the remaining terms. For the resulting $Q$, writing $\tau$ for the distance of $\E G$ to the nearest quarter, put
\[
                 D=\E(G-Q)^2\le \tau^2+W+R .
\]
We claim $D\ge\tau$. In bits $z_i=(1-x_i)/2$ the polynomial $4Q$ modulo four is a constant plus a linear form with even coefficients. An even constant gives either integers everywhere or strict half-integers on at least half the cube. For integer $Q$, $D\ge|\E(G-Q)|=\tau$. In the half-integer case $D\ge1/8\ge\tau$.

For odd constant, $4Q$ modulo four equals $\sigma\chi_L$ for some sign $\sigma$ and character $\chi_L=\prod_{i\in L}x_i$. The nearest integer $Q_0=Q-\sigma\chi_L/4$ satisfies
\[
 D\ge 1/16+\tfrac12\E|G-Q_0|
\]
by the pointwise inequality $(k\pm1/4)^2\ge1/16+|k|/2$ for integers $k$. If $L\ne\varnothing$, $|\E(G-Q_0)|=\tau$. Otherwise $|\E(G-Q_0)|\ge1/4-\tau$. Both cases yield $D\ge\tau$, since $\tau\le1/8$. Thus every even integer-valued $G$ satisfies
\begin{equation}\label{arithmetic}
                         W+R\ge\tau(1-\tau).
\end{equation}

For the original $G$ we also claim $D\ge1/4-\nu$. If $Q$ is integer-valued, its polynomial in the bits $z_i$ has integer coefficients by Boolean inversion. Thus the probability that $Q$ is even is zero or at least $1/4$, since $1+Q$ modulo two has degree at most two. For a nonzero binary polynomial, fix all bits outside a monomial of maximal degree. Its coefficient stays nonzero, so some assignment of the remaining bits gives one. Here $\Pr(G\text{ even})=\nu\in(1/8,1/4)$, so its distance from any such probability is at least $1/4-\nu$. A parity mismatch costs at least one unit of squared error.
Strict half-integers on at least half the cube cost at least $1/8$. For odd constant the integer polynomial $Q_0$ still has degree at most two modulo two in the $z_i$, since terms of degree $k\ge3$ from $\chi_L/4$ are multiples of $2^{k-2}$. Hence $D\ge1/16+(1/4-\nu)/2\ge1/4-\nu$. Together with \eqref{R} this yields
\begin{equation}\label{lower}
 W\ge1/4-2(7/24)^2-(1/24)^2+R=5/64+R .
\end{equation}

\section{Controlling all fourth-degree terms together}\label{sec:fourth}
Write $y_e=8\epsilon_e\in[0,1]$, $H=\sum_e y_e^2=64W$, and $w(y)=y/(2-y)$. We have $R>0$ by \eqref{var} and \eqref{lower}. Put
\[
 p=\frac{W}{R}\ge1+\frac{5}{64R}\ge\frac{58}{13},\qquad
 H=64Rp\le\frac{13}{9}p,\qquad \lambda=p-\frac15.
\]
For even sets $S$ of size $k\ge4$, put $v_S=\frac{2}{k-2}\sum_{e\subset S}w(y_e)$ and $b_S=\frac{k-2}{2}\ff(S)^2$. The weighted bound of Section~\ref{sec:rounding} gives
\begin{equation}\label{weighted}
               pR\le\sum_S b_Sv_S,\qquad \sum_S b_S=R .
\end{equation}

\noindent\textbf{At most four sets can have $v_S>\lambda$.}
We use $w(y)\le y$ and $9w(y)\le1+8y^2$, the latter by $(1-y)(1-2y)^2\ge0$ after clearing a positive factor. For $k=6,8$,
\[
 v_S\le\frac{2}{9(k-2)}\left(\binom{k}{2}+8H\right)\le\lambda .
\]
For $k\ge10$, Cauchy--Schwarz gives $v_S\le2\sqrt{\binom{k}{2}H}/(k-2)\le\sqrt{45H}/4\le\lambda$. The factor $\sqrt{\binom{k}{2}}/(k-2)$ decreases for $k\ge 4$. The last comparisons follow by substituting $H\le13p/9$ and checking $p=58/13$, since the upper bounds divided by $p$ are nonincreasing. In the closest comparison, $\sqrt{290}/4<277/65$.

Two distinct exceptional four-sets must share a triple. If they meet in at most two points, they share at most one pair, so their $v$-sum is at most $(12+8(H+1))/9<2\lambda$. A collection of four-sets pairwise meeting in triples either shares a common triple or is contained in a five-set. Indeed, fix two members $T\cup\{i\},T\cup\{j\}$ with common triple $T$. Any member missing a point of $T$ must contain both $i,j$ and two points of $T$. Its presence forces every member containing $T$ to be one of the first two.

For five members with a common triple, the $v$-sum is at most $(30+8(H+12))/9$, counting the three common pairs four extra times. For all five four-subsets of a five-set it is at most $(30+24H)/9$, since each pair occurs three times. Both bounds are below $5\lambda$, again by $H\le13p/9$ and $p\ge58/13$. This proves the assertion.
\noindent\textbf{Bounding the four possible exceptions.}
For each four-set $S$ let $x=|\ff(S)|$. Subtract from $G$ the indicator that all four bits of $S$ agree, multiplied by the sign of $\ff(S)$ (take sign $+1$ at zero). The indicator has coefficient $1/8$ at each even subset of $S$ and zero elsewhere. The new function $G'$ is even and integral. Its corresponding parameters are
\[
 R'=R+1/64-x/4,\quad
 W'=W+6/64-\tfrac14\sum_{e\subset S}\epsilon_e,\quad
 \tau'=3/8-m\ge1/12 .
\]
Indeed each of the six affected distances changes from $\epsilon_e$ to $1/8-\epsilon_e$, and $1/4<m\le7/24$. Applying \eqref{arithmetic} to $G'$ gives
\[
 v_S\le\sum_{e\subset S}y_e
 \le H/2+32R+32(7/64-11/144)-8x\le H/2+16/9-8x .
\]
Write $s=(32R-1)p+16/9+1/5$. For an exception,
\[
             0<b_S(v_S-\lambda)\le x^2(s-8x)\le s^3/432
\]
if $x>0$, by maximizing at $x=s/12$. Zero coefficients have no effect. Because $32R-1<0$, we have $s\le h(R):=(32R-1)(1+5/(64R))+16/9+1/5$. The derivative $h'(R)=32+5/(64R^2)$ is positive. If $R\le19/1000$, then $s\le h(19/1000)<0$, so no positive contribution is possible. Otherwise $s\le(32R_*-1)(58/13)+16/9+1/5=48/65<739/1000$. We obtain from \eqref{weighted}
\[
 \frac R5\le\sum_S b_S(v_S-\lambda)
 \le\frac4{432}(739/1000)^3 <\frac{19}{5000}<\frac R5.
\]
This contradiction proves \eqref{improved}.

\section{The boundary estimate}
Let $F(x)$ denote the influence of the initial binary segment of density $x$ in a cube of sufficiently large dimension, for dyadic $x$. This is unchanged by adding free bits. Splitting by the leading bit gives
\[
 F(x)=2x+\tfrac12 F(2x)\quad(0\le x\le1/2),\qquad F(1-x)=F(x).
\]
Ellis and Leader \cite[Theorem 2]{EL} show that any antipodal set of density $x\le1/2$ has influence at least
\[
                              g(x)=2x+F(x).
\]
For clarity, their minimizing family is the union of a binary segment of density $x/2$ and its antipode. The segments fix the first two leading bits oppositely, so there are no edges between them. Their combined influence is $2F(x/2)=2x+F(x)$.

Iterating the recursion gives the continuous extension
\[
 F(x)=\sum_{j\ge0}2^{1-j}\operatorname{dist}(2^jx,\mathbb Z).
\]
This is twice the Takagi function \cite{AK}. We have $g(x)\ge2$ for $1/3\le x\le1/2$. Indeed, extend $g(y)=2y+F(y)$ to $[0,1]$. For $y\ge1/2$ the first term gives $F(y)\ge2(1-y)$. For $1/3\le x\le1/2$, two iterations give $g(x)-2=(g(4x-1)-2)/4$. If $x>1/3$, each iteration multiplies the distance from $1/3$ by four until the iterate belongs to $[1/2,1]$. At $x=1/3$ the identity itself gives $g(1/3)=2$.

We also have $F(x)\ge4x$ for $0\le x\le1/3$. For $x\le1/4$ use the first two terms of the series. For $1/4\le x\le1/3$ use $F(2x)=F(1-2x)\ge 4x$ by the bound on $g$. Consequently $F(x)\ge6x$ up to $1/6$, and $F(x)\ge1$ on $[1/6,1/2]$. For this last assertion use $g(2x)\ge2$ in the recursion for $F(x)$.

\noindent\textbf{The final comparison.} We know $c+d\ge17/24$ and $d-c\le1/8$. If $c\ge1/3$ we are done. Otherwise $7/24\le c<1/3$ and $d>3/8$. Put $a=3-8c$ and $b=8d-3$. Then $1/3<a\le2/3$ and $a-1/3\le b\le1-a$. The recursion gives
\[
              g(c)+g(d)=4+\tfrac18(F(a)+F(b)-4a).
\]
We show $F(a)+F(b)\ge4a$ on this closed triangular region, including $a=1/3$. For $a\le1/2$, $F(a)\ge2-2a$ and $F(b)\ge6(a-1/3)$ by the preceding estimates and symmetry, since $\min(b,1-b)\ge a-1/3$. For $1/2\le a\le7/12$, $F(b)\ge1$ and
\[
 F(a)=1+\tfrac14 F(4a-2)\ge1+(4a-2),
\]
using $F(x)=1+F(4x-1)/4$ on $[1/4,1/2]$ and symmetry.

For $7/12\le a\le2/3$ write $u=a-1/2$ and $v=1/2-b$. We have $u\le v\le1/4$ and $u+v\le1/3$. Put $a'=4u$, $b'=\min(4v,1-4v)$. Then $1/3\le a'\le2/3$ and $a'-1/3\le b'\le1-a'$. Indeed $a'\le4v\le4/3-a'$ gives both lower bounds for the minimum, and $1-4v\le1-a'$ gives the upper bound. Thus
\[
       F(a)+F(b)-4a=\tfrac14\big(F(a')+F(b')-4a'\big).
\]
Iteration either reaches a proved case or drives the original difference to zero by boundedness. This finishes Theorem~\ref{bool} by \eqref{sub}.\hfill$\square$

\section{Application to union closure}
We may adjoin $\varnothing$, since this only makes the conclusion stronger. For $n=1$ the result is immediate. Let $\cH$ consist of the complements of members of $\F$, use $x_i=1$ for membership, put $f=2\mathbf1_{\cH}-1$, and write $\beta=|\cH|/2^n$. In a counterexample all $b_i=\ff(\{i\})$ are positive.

Let $I_i^+,I_i^-$ be the fractions of $i$-edges on which $f$ rises or falls in the increasing direction. Then $b_i=I_i^+-I_i^-$, so $I(f)+B=2\sum_i I_i^+$. Each missing set in $\cH$ has at most one immediate superset in $\cH$ by intersection closure. Under complementation the missing sets with such a superset are precisely the upper shadow of $\F$ outside $\F$. By Karpas \cite[Theorem 1.3]{K} there are at most $2^{n-1}$ of these. It follows that
\[
                  I(f)+B\le \min\{2,4(1-\beta)\}.
\]
For $17/48\le\beta<1/2$, Theorem~\ref{bool} forces $B=0$, impossible. For $\beta\ge1/2$, Parseval gives $I(f)+B\ge8\beta(1-\beta)+\sum_i b_i(1-b_i)>4(1-\beta)$. Indeed, $b_i=1$ would force $f=x_i$ everywhere and $b_j=0$ for every $j\ne i$, whereas $n\ge2$ and all the $b_j$ are positive. This proves Theorem~\ref{main}.\hfill$\square$

\paragraph{Sharpness of the profile comparison.}
For odd $k\ge3$, let $c_k=2^{-k}\lfloor 2^k(7/24)\rfloor$ and $d_k=c_k+1/8$. Then
\[
 (c_k+d_k)/2=17/48-1/(3\cdot 2^k),\qquad
 g(c_k)+g(d_k)=4-4\cdot2^{-k}.
\]
Indeed $7/24$ and $5/12$ have binary expansions beginning with $010$
and $011$, respectively, followed by repetitions of $01$. Truncation
at odd $k$ leaves a tail equal to $2^{-k}/3$. Moving from $k$ to $k+2$
increases each endpoint by $2^{-k-2}$. The first $k$ terms of the
series for $F$ are linear on the two half-open dyadic cells. Their
slopes are twice the number of zeros minus twice the number of ones
among the first $k$ bits, so the two slopes cancel. At each endpoint the
remaining terms increase by $2^{-k}F(1/4)=2^{-k}$, and the two
linear terms $2c+2d$ increase by a further $2^{-k}$. The stated
formula now follows by induction from $(c_3,d_3)=(1/4,3/8)$.
Thus the two scalar hypotheses $d-c\le1/8$ and $(c+d)/2\ge17/48$
cannot yield a smaller density threshold by themselves. Realizability
of these parameters by a counterexample is a separate question.

\paragraph{AI disclosure.} The manuscript text was primarily generated using
OpenAI Codex. The author reports having checked and understood all parts.

\end{document}